\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Exponential rate of antimagic labelings of trees},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C78, 05A16, 05C05, 60C05},
  pdfkeywords={antimagic labeling, tree, asymptotic enumeration, entropy, random greedy process, semi-queens, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\cU}{\mathcal U}

\newcommand{\eps}{\varepsilon}
\newcommand{\Pro}{\mathbb P}
\newcommand{\E}{\mathbb E}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{base}{0.6555}{%
  \ifstrequal{#1}{ent}{0.030}{%
  \ifstrequal{#1}{gamma}{0.4224}{%
  \ifstrequal{#1}{linnum}{-2.013}{%
  \ifstrequal{#1}{lognum}{-2.014}{%
  \ifstrequal{#1}{path10}{72{,}244}{%
  \ifstrequal{#1}{path3}{2}{%
  \ifstrequal{#1}{path4}{6}{%
  \ifstrequal{#1}{path5}{16}{%
  \ifstrequal{#1}{path6}{92}{%
  \ifstrequal{#1}{path7}{352}{%
  \ifstrequal{#1}{path8}{1910}{%
  \ifstrequal{#1}{path9}{10{,}892}{%
  \ifstrequal{#1}{pathm}{10}{%
  \ifstrequal{#1}{rate10}{0.392}{%
  \ifstrequal{#1}{rate3}{0.366}{%
  \ifstrequal{#1}{rate4}{0.347}{%
  \ifstrequal{#1}{rate5}{0.403}{%
  \ifstrequal{#1}{rate6}{0.343}{%
  \ifstrequal{#1}{rate7}{0.380}{%
  \ifstrequal{#1}{rate8}{0.381}{%
  \ifstrequal{#1}{rate9}{0.390}{%
  \ifstrequal{#1}{tmax}{0.733}{%
  \ifstrequal{#1}{treem}{8}{%
  \ifstrequal{#1}{treenum}{93}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{path10}{seventy-two thousand two hundred forty-four}{%
  \ifstrequal{#1}{path3}{two}{%
  \ifstrequal{#1}{path4}{six}{%
  \ifstrequal{#1}{path5}{sixteen}{%
  \ifstrequal{#1}{path6}{ninety-two}{%
  \ifstrequal{#1}{path7}{three hundred fifty-two}{%
  \ifstrequal{#1}{path8}{one thousand nine hundred ten}{%
  \ifstrequal{#1}{path9}{ten thousand eight hundred ninety-two}{%
  \ifstrequal{#1}{pathm}{ten}{%
  \ifstrequal{#1}{treem}{eight}{%
  \ifstrequal{#1}{treenum}{ninety-three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}%
}

\title[Exponential rate of antimagic labelings of trees]{Exponential rate of antimagic labelings of trees}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\subjclass[2020]{05C78, 05A16, 05C05, 60C05}
\keywords{antimagic labeling, tree, asymptotic enumeration, entropy, random greedy process, semi-queens, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $10$ of $10$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/exponential-rate-antimagic-labelings-trees}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Label the $m$ edges of a tree $T$ bijectively with $1,\dots,m$, and let $A(T)$ be the number of labelings with distinct vertex sums. Liu asked whether, for a constant $\gamma>0$, $A(T)/m!$ is $\exp(-\gamma m+o(m))$ for paths and at least $\exp(-\gamma m-o(m))$ uniformly for all trees. We prove both. The constant is the minimum of a convex entropy functional, and $0.4018<\gamma\le1/2$. Uniformly over trees with $\ell$ leaves and $b$ vertices of degree above two, $\log(A(T)/m!)$ lies between $-\gamma m+\ell/20+(\gamma-\kappa)b-o(m)$ and $-\gamma m+C_0\ell\log(em/\ell)+o(m)$, with constants $C_0$ and $\kappa<0.395$. So trees with $m\to\infty$ have the rate of paths exactly when $\ell=o(m)$. For fixed $B\ge1$ and $C>1$ the lower bound holds if $o(m)$ vertices also occupy up to $B-1$ shifts of their sums by numbers in $[m+1,Cm]$, all occupied values must differ, and $o(m)$ values in $[m+1,Cm]$ are forbidden. If $T$ is a hub with $m-2k$ leaves and $k$ legs of length two, $m\ge100$ and $1\le k\le m/10$, then $|\log(A(T)/m!)+k\log2|\le40k^2/m$. Companion result page: \url{https://mathdiscoveries.org/results/exponential-rate-antimagic-labelings-trees}.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Label the $m$ edges of a tree $T$ with $1,\dots,m$, each number once, and let $s(v)$ be the sum of the labels at the edges of the vertex $v$. The labeling is \emph{antimagic} if the $m+1$ vertex sums are pairwise distinct. Let $A(T)$ be the number of antimagic labelings. So $A(T)/m!$ is the probability that a uniformly random labeling is antimagic. Hartsfield and Ringel~\cite{HR} conjectured that every connected graph other than $K_2$ has an antimagic labeling and singled out trees. For large trees this is now known, and Liu~\cite{Liu} proved more: on a path the probability is $\exp(-\Theta(m))$. Liu also asked whether it is $\exp(-\gamma m+o(m))$ for a constant $\gamma>0$, and whether no tree has a smaller probability on this scale.

We prove both. The constant is minus the maximum in the entropy problem that Oakwood~\cite{OakQ} found for permutations with distinct differences. A sequence of trees has the rate of the path exactly when it has $o(m)$ leaves.

\subsection{The variational problem}
\label{sec:problem}

All logarithms are natural, and $0\log0=0$. For $0\le u\le1$ put
\begin{equation}\label{eq:D}
D(u)=u+(1-u)\log(1-u)=\sum_{j\ge2}\frac{u^j}{j(j-1)}.
\end{equation}
The function $D$ is increasing and convex, with $D(0)=0$ and $D(1)=1$. For a probability density $f$ on $[0,1]^2$, extended by zero, let $\sigma_f(s)=\int f(x,s-x)\,dx$ be the density of $x+y$. Call $f$ \emph{admissible} if both marginals are uniform on $[0,1]$ and $\sigma_f\le1$ almost everywhere, and put
\begin{equation}\label{eq:gamma}
\Phi(f)=\int_{[0,1]^2}f\log f+\int_0^2D(\sigma_f(s))\,ds,\qquad\gamma=\inf\Phi(f)
\end{equation}
over admissible $f$. For $d\ge1$ let $g_d$ be the density of the sum of $d$ independent uniform variables on $[0,1]$, given by $g_1=1_{[0,1]}$ and $g_{d+1}(s)=\int_0^1g_d(s-x)\,dx$. Let $\kappa=\int_0^3D(g_3(s))\,ds$.

\begin{lemma}[Uniform sums]\label{lem:uniform}
For $d\ge1$ the function $g_d$ defined by this recursion is nonnegative, vanishes outside $[0,d]$, and is the density of the sum of $d$ independent uniform variables on $[0,1]$.
\end{lemma}

\begin{proposition}[Constants]\label{prop:constants}
We have $0.4018<\gamma\le\frac12$ and $\kappa<0.395$.
\end{proposition}

\begin{proposition}[Minimizer]\label{prop:minimizer}
The infimum $\gamma$ is attained by an admissible $f$ that is, up to null sets, invariant under $(x,y)\mapsto(y,x)$ and $(x,y)\mapsto(1-x,1-y)$. Every admissible density with the value $\gamma$ agrees with $f$ almost everywhere.
\end{proposition}

From now on $f$ is this minimizer, $t=\sigma_f$ and $I=\int f\log f$. Oakwood's certified enclosure gives $\gamma=0.422428$ to six places (Section~\ref{sec:prior}).

\subsection{Results}
\label{sec:results}

Let $T$ be a tree with $m\ge2$ edges. It has $n_d$ vertices of degree $d$, $\ell=n_1$ leaves and $b=\sum_{d\ge3}n_d$ \emph{branch vertices}. Put $\lambda=\ell/m$ and
\begin{gather}
w=\frac1m\Bigl(n_2t+\sum_{d\ge3}n_dg_d\Bigr),\label{eq:load}\\
\begin{aligned}
G(T)={}&\frac{n_2}mI+\int_0^1\bigl[D(\min(1,\lambda+w))-D(\lambda)\bigr]ds\\
&+\int_1^\infty D(w)\,ds.
\end{aligned}\label{eq:G}
\end{gather}

An error is \emph{uniformly} $o(m)$ over a family of trees, possibly with further data, if for every $\eps>0$ there is an $M$ such that it is at most $\eps m$ in absolute value for all members with $m\ge M$ edges. We set $\log0=-\infty$, so each lower bound below also says that the count is positive for large $m$.

The first theorem allows a few vertices to occupy several values and a few values to be forbidden. Let $Z$ and, for every vertex $v$, $F_v\ni0$ be finite sets of integers. Let $N=N(T,F,Z)$ be the number of labelings for which the numbers $s(v)+a$, $a\in F_v$, are distinct for different pairs $(v,a)$ and none of them is in $Z$. If $F_v=\{0\}$ for all $v$ and $Z=\emptyset$, then $N=A(T)$.

\begin{theorem}[Lower bound with lists]\label{thm:lists}
Fix an integer $B\ge1$, a real $C>1$ and a sequence $\eps_m\to0$. Consider all trees with $m$ edges and all $F$, $Z$ such that $|F_v|\le B$ and $0\in F_v\subseteq\{0\}\cup[m+1,Cm]$ for every $v$, $Z\subseteq[m+1,Cm]$, and
\begin{equation}\label{eq:sparse}
|Z|+|\{v:F_v\ne\{0\}\}|\le\eps_mm.
\end{equation}
Then, uniformly over these data,
\begin{align}
\log\frac N{m!}&\ge-m\,G(T)-o(m),\label{eq:A1}\\
\log\frac N{m!}&\ge-\gamma m+\frac\ell{20}+(\gamma-\kappa)b-o(m).\label{eq:A2}
\end{align}
\end{theorem}

\begin{theorem}[All trees]\label{thm:trees}
There is an absolute constant $C_0$ such that, uniformly over all trees with $m$ edges,
\begin{multline}\label{eq:B}
-\gamma m+\frac\ell{20}+(\gamma-\kappa)b-o(m)\le\log\frac{A(T)}{m!}\\
\le-\gamma m+C_0\,\ell\log\frac{em}\ell+o(m).
\end{multline}
\end{theorem}

By Proposition~\ref{prop:constants}, $\gamma>\kappa$. Let $P_{m+1}$ be the path with $m$ edges.

\begin{corollary}[Paths]\label{cor:path}
We have $\log(A(P_{m+1})/m!)=-\gamma m+o(m)$.
\end{corollary}

\begin{corollary}[Paths are asymptotically minimal]\label{cor:minimal}
Uniformly over all trees $T$ with $m$ edges, $\log(A(T)/m!)\ge-\gamma m-o(m)$ and $\log A(T)\ge\log A(P_{m+1})-o(m)$.
\end{corollary}

\begin{theorem}[Equality case]\label{thm:equality}
Let $T_1,T_2,\dots$ be any sequence of trees, where $T_i$ has $m_i$ edges and $\ell_i$ leaves. Then $\log(A(T_i)/m_i!)=-\gamma m_i+o(m_i)$ if and only if $\ell_i=o(m_i)$.
\end{theorem}

Both conditions concern only the members with many edges, and nothing is assumed about the $m_i$. One might hope for a bound with a cost $\gamma$ for each vertex of degree two, a cost $\kappa$ for each branch vertex, and no cost for leaves. This fails. For $1\le k\le m/2$ let $B_{m,k}$ be the tree with $m$ edges formed by a hub with $m-2k$ leaves and $k$ legs of length two.

\begin{lemma}[The tree $B_{m,k}$]\label{lem:spider}
Let $2k\le m$. Join the vertex $0$ to $1,\dots,m-k$ and, for $1\le j\le k$, the vertex $j$ to $m-k+j$. The result is a tree on $0,\dots,m$. The vertex $0$ has degree $m-k$, with $m-2k$ neighbors of degree one and $k$ of degree two, each joined to one further vertex, a leaf. There are no other vertices.
\end{lemma}

\begin{theorem}[Legs of length two]\label{thm:spider}
For $m\ge100$ and $1\le k\le m/10$, $\bigl|\log(A(B_{m,k})/m!)+k\log2\bigr|\le40k^2/m$.
\end{theorem}

\begin{corollary}[No bound with only the costs $\gamma$ and $\kappa$]\label{cor:degree}
We have $\gamma\le\frac12<\log2$, and there are $\delta>0$ and $M$ such that for every $m\ge M$ some tree $T$ with $m$ edges has $A(T)>0$ and $\log(A(T)/m!)<-\gamma n_2-\kappa b-\delta m$.
\end{corollary}

In Theorem~\ref{thm:spider} the error is smaller than $k\log2$ if $k<m/58$. So a vertex of degree two can cost about $\log2>\gamma$: in $B_{m,k}$ the sum at a middle vertex must avoid the leaf labels, which fill almost all of $[1,m]$ if $k/m$ is small. The sparsity~\eqref{eq:sparse} cannot be dropped.

\begin{proposition}[Dense lists]\label{prop:sparse}
On the path with $m$ edges let $F_v=\{0,m+1\}$ for every vertex $v$ and $Z=\{m+1\}$. Then $N=0$.
\end{proposition}

All numbered statements of this introduction are proved in Lean~4 (Section~\ref{sec:lean}). The errors $o(m)$ and the constant $C_0$ are not explicit. So the asymptotic bounds say nothing about a given tree, and it remains open whether $P_n$ has the fewest antimagic labelings among the trees with $n$ vertices for every $n\ge4$~\cite{Hughes}.

\subsection{Where the constant comes from}
\label{sec:idea}

On a path, let $x$ and $y$ be the labels of consecutive edges, divided by $m$. If the pairs $(x,y)$ have density $f$, the number of labelings loses a factor $\exp(-m\int f\log f)$. The inner sums use a proportion $\sigma_f(s)$ of the integers near $sm$, and if they fell at random, they would be distinct with probability $\exp(-m\int D(\sigma_f)+o(m))$. The best $f$ gives $\gamma$. In~\eqref{eq:G} a leaf also occupies its label as a sum, and in the continuous model of Section~\ref{sec:pieces} the sum at a vertex of degree $d\ge3$ has the density $g_d$.

For the lower bound we cut the tree into pieces of bounded size, label whole pieces by a weighted random greedy process and count its outcomes (Sections~\ref{sec:greedy}--\ref{sec:initial}). The edges left over and the vertices where the tree was cut are repaired by exchanges of labels (Section~\ref{sec:repair}). Section~\ref{sec:star} treats trees in which almost all vertices are leaves. The upper bound is an entropy estimate (Section~\ref{sec:upper}).

\section{Prior work}
\label{sec:prior}

\emph{Counting antimagic labelings.} Liu~\cite[Theorem~1]{Liu} proves for connected graphs with $n$ vertices, $n$ large, $m$ edges and $q$ vertices that are not leaves that a random labeling is antimagic with probability at least $\exp(-Cqn/m)$, with a matching upper bound if a fixed proportion of these $q$ vertices has bounded degree. For paths this is $\exp(-\Theta(n))$. For $m/n\to\infty$ the asymptotic minimum of its logarithm is found~\cite[Theorem~2]{Liu}. The introduction of~\cite{Liu} notes that all labelings of a star with at least two edges are antimagic, and about half of them if one edge is subdivided, the case $k=1$ of Theorem~\ref{thm:spider}. Section~10 there asks the question that Corollaries~\ref{cor:path} and~\ref{cor:minimal} answer. For trees with $o(m)$ nonleaves, Theorem~1 there already contains~\eqref{eq:A1} if $F_v=\{0\}$ for all $v$ and $Z=\emptyset$. Among the trees with $n$ vertices, $4\le n\le10$, only the path has the fewest antimagic labelings~\cite{Hughes}. For a fixed graph, the number of antimagic labelings with labels from a growing interval is a quasi-polynomial~\cite[Theorem~7.1]{BZ}.

\emph{The constant.} Oakwood~\cite[Theorem~1]{OakQ} shows that the number $a(n)$ of permutations $\pi$ of $\{0,\dots,n-1\}$ with distinct differences $\pi(i)-i$ satisfies $\log(a(n)/n!)=Vn+o(n)$, where $V$ is the maximum of an entropy functional. The reflection $y\mapsto1-y$ turns it into $-\Phi$, so $V=-\gamma$, and the certified enclosure there begins $e^{-\gamma}=0.65545318586834740913\ldots$ This gives the upper bound for paths: if $\varphi_1,\dots,\varphi_m$ are the labels along the path, then $0\to\varphi_1\to\dots\to\varphi_m\to0$ is a cyclic permutation $\pi$ whose sums $x+\pi(x)$ are the vertex sums, and reversing one coordinate turns sums into differences. So $A(P_{m+1})\le a(m+1)$. This gives no lower bound, since only cyclic permutations arise, and nothing about other trees. Our proof does not use it. By its summary the limit in~\cite{OakQ} has a Lean proof, and the enclosure is a separate rational computation.

\emph{Method.} An entropy bound from above and a weighted random process from below, both steered by a limiting density, are the scheme of Simkin's work on $n$ queens~\cite{Simkin}. The random order in the entropy bound follows Luria~\cite[Theorem~3.1]{Luria}. Oakwood~\cite[Lemma~5.1]{OakA} bounds weighted permutations with distinct scores from below by a random greedy process; in Proposition~\ref{prop:initial} whole pieces of a tree are labeled at once. Bowtell and Keevash~\cite{BK} treat toroidal and classical $n$ queens, and Eberhard, Manners and Mrazovi\'c~\cite[Theorem~1.2]{EMM} count permutations with distinct sums modulo an odd $n$.

\emph{Existence.} Gao and Shan~\cite[Theorem~1.4]{GS} prove that every connected graph with at least $10^{795}$ vertices is antimagic, and Ulyanov~\cite[Theorem~1.2]{Uly} proves it for trees with at least $10^{28}+1$ vertices; for the trees with $3$ to $25$ vertices labelings are listed in~\cite{BS}. Without an explicit bound this also follows from Corollary~\ref{cor:minimal} for trees. Spiders, the trees with exactly one vertex of degree above two, are antimagic by Shang~\cite{Shang}. For $m-k\ge3$ the tree $B_{m,k}$ is a spider. It is then also covered by~\cite[Theorem~3]{CLLP} and, if $2k<m$, by~\cite[Proposition~2.8]{MT}. If labels may be repeated, distinct sums are possible for every bipartite graph without isolated vertices and components $K_2$~\cite[Theorem~3]{BF}.

We know~\cite{Shang} only from its summary and~\cite{BS} from its description, and we did not read~\cite{HR} and~\cite{McD}.

In our searches we found no earlier proof of Theorems~\ref{thm:lists}--\ref{thm:equality} or of Theorem~\ref{thm:spider} for $k\ge2$.

\section{Trees with legs of length two}
\label{sec:legs}

Lemma~\ref{lem:spider} is read off from the construction. Lemma~\ref{lem:uniform} is the convolution formula.

\begin{proof}[Proof of Theorem~\ref{thm:spider}]
Label $B_{m,k}$ uniformly at random. Let $y_i$ and $x_i$ be the labels of the inner and the outer edge of leg $i$. The leaf sums are all labels except the $y_i$, and the sum at the hub is at least $m(m+1)/2-km\ge0.4m^2>2m$. So the labeling is antimagic if and only if the sums $x_i+y_i$ are distinct and each of them exceeds $m$ or lies in $\{y_1,\dots,y_k\}$.

\emph{Upper bound.} Choose the $y_i$ first and then $x_1,\dots,x_k$ in turn. If $x_i+y_i>m$, then $x_i$ is one of $y_i$ values, and $x_i+y_i=y_j$ leaves at most $k$ values. At least $m-2k$ labels are available at each step. With $(m)_k=m(m-1)\cdots(m-k+1)$,
\[
\frac A{m!}\le\sum_{y_1,\dots,y_k}\prod_i\frac{y_i+k}{m-2k}\Big/(m)_k\le\frac{m^k}{(m)_k}\Bigl[\frac{\frac{m+1}2+k}{m-2k}\Bigr]^k.
\]
As $-\log(1-x)\le x/(1-x)$ and $\log(1+x)\le x$, the first factor contributes at most $\sum_{i<k}\frac i{m-i}\le\frac59k^2/m$ to the logarithm. The second, multiplied by $2^k$, contributes at most $k\bigl[\frac{1+2k}m+\frac{2k}{m-2k}\bigr]\le\frac{11}2k^2/m$. The total is at most $7k^2/m$.

\emph{Lower bound.} It is enough that the sums $x_i+y_i$ are distinct and exceed $m$. Choose the pairs $(x_i,y_i)$ successively. If $r<k$ legs are labeled, let $\rho_1<\dots<\rho_{m-2r}$ be the remaining labels. Since $\rho_i\ge i$, at least $\sum_{i=2r+1}^{m-2r}(i-2r)\ge\frac12(m-4r)^2$ ordered pairs of remaining labels, equal ones allowed, have a sum above $m$. At most $m$ of them have $x=y$, and at most $rm$ repeat one of the $r$ earlier sums. There are at most $m^2$ ordered pairs, so the conditional probability $p_r$ of success is at least $\frac12(1-4r/m)^2-(r+1)/m$. As $r\le m/10$ and $m\ge100$, this gives $p_r\ge0.07$ and $p_r\ge\frac12-(5r+1)/m$. If $2p_r<1$, then $\log(2p_r)\ge-(1-2p_r)/0.14\ge-(10r+2)/(0.14m)$, and otherwise $\log(2p_r)\ge0$. Since $\sum_{r<k}(10r+2)=5k^2-3k$, we get $\log(A/m!)+k\log2\ge-5k^2/(0.14m)\ge-40k^2/m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:degree}]
By Proposition~\ref{prop:constants}, $\gamma\le\frac12<\log2$. Fix $0<\eps<\min(\frac1{10},\frac1{80}(\log2-\frac12))$ and $k=\lfloor\eps m\rfloor$. For large $m$ the hub is a branch vertex, so $n_2=k$ and $b=1$, and by Theorem~\ref{thm:spider} $\log(A(B_{m,k})/m!)+\gamma n_2+\kappa b$ is at most
\[
-k\Bigl(\log2-\gamma-\frac{40k}m\Bigr)+\kappa\le-\frac k2\Bigl(\log2-\frac12\Bigr)+\kappa,
\]
at most $-\delta m$ for some $\delta>0$ and all large $m$.
\end{proof}

\begin{remark}[The function $G$ is not always the rate]\label{rem:notsharp}
Let $T=B_{m,k}$ with $m\ge100$ and $c=k/m\le\frac1{10}$, so $n_2=k$ and $\lambda=1-c$. On $[0,1]$, $w\ge ct$ and $D(1-c+ct)-D(1-c)=cD(t)+ct\log\frac1c$. As $I\ge0$ (Lemma~\ref{lem:sums}) and $\int_0^1t=\frac12$, $G(T)\ge\frac c2\log\frac1c$. By Theorem~\ref{thm:spider} the true cost per edge is at most $c\log2+40c^2$, less for small $c$. So~\eqref{eq:A1} is not sharp for every tree.
\end{remark}

\section{The variational problem}
\label{sec:variational}

\begin{lemma}[Weak duality]\label{lem:dual}
For bounded measurable $u$ on $[0,1]$ and $v$ on $[0,2]$ put
\begin{align*}
J(u,v)={}&3+2\int u+\int v-\int_0^2e^v\\
&-\iint_{[0,1]^2}e^{u(x)+u(y)+v(x+y)}\,dx\,dy.
\end{align*}
Then $\Phi(F)\ge J(u,v)$ for every admissible $F$. Equality holds if $F(x,y)=e^{u(x)+u(y)+v(x+y)}$ and $1-\sigma_F=e^v$ almost everywhere.
\end{lemma}
\begin{proof}
Put $H=1-\sigma_F\ge0$ on $[0,2]$. Then $\int H=1$, and $D(\sigma_F)=\sigma_F+H\log H$ gives $\Phi(F)=1+\int F\log F+\int H\log H$. For $r\ge0$ and real $X$ we have $r\log r\ge rX+r-e^X$, with equality at $r=e^X$. Apply this to $F$ with $X=u(x)+u(y)+v(x+y)$ and to $H$ with $X=v$. By the marginals the linear terms add up to $2\int u+\int(\sigma_F+H)v=2\int u+\int v$, and the masses contribute $2$.
\end{proof}

\begin{lemma}[Form of the minimizer]\label{lem:form}
The infimum $\gamma$ is attained by a density, unique up to null sets, of the form
\begin{equation}\label{eq:form}
f(x,y)=a(x)a(y)h(x+y),\qquad h=1-\sigma_f,
\end{equation}
with $a$ continuous and positive on $[0,1]$ and $h$ continuous and positive on $[0,2]$. It is symmetric in $x,y$ and under $(x,y)\mapsto(1-x,1-y)$, so $t(s)=t(2-s)$; also $\max t<1$, and
\begin{equation}\label{eq:gammavalue}
\gamma=1+2\int_0^1\log a+\int_0^2\log h.
\end{equation}
\end{lemma}
\begin{proof}
\emph{A maximizer in a box.} Let $M\ge1$ and restrict to $|u|\le M$. Put $a=e^u$, extended by zero, and $c_a(s)=\int a(x)a(s-x)\,dx\in[0,e^{2M}]$. For given $u$, $J$ is maximal for
\begin{equation}\label{eq:optimalv}
e^v=1/(1+c_a),
\end{equation}
and then $v\in[-\log(1+e^{2M}),0]$. So we restrict $v$ to this interval. $J$ is concave, since the exponents are linear in $(u,v)$, and on the product of the two boxes it is continuous in $L^2$. The box is weakly compact and the superlevel sets are weakly closed. So $J$ has a maximizer $(u,v)$ there, and it satisfies~\eqref{eq:optimalv}.

\emph{Bounds independent of $M$.} Let $F_0=1+\frac12(2x-1)(2y-1)$. It has uniform marginals and values in $[\frac12,\frac32]$. On $[0,1]$, $\sigma_{F_0}(s)=s+\frac12(s-2s^2+\frac23s^3)$ increases to $\frac56$. By symmetry $H_0=1-\sigma_{F_0}\in[\frac16,1]$ on $[0,2]$. With $X(x,y)=u(x)+u(y)+v(x+y)$ we have $2\int u+\int v=\iint F_0X+\int H_0v$, so
\[
0=J(0,0)\le J(u,v)=3+\iint(F_0X-e^X)+\int(H_0v-e^v).
\]
Since $rX-e^X\le c-|X|/6$ for an absolute $c$, all real $X$ and $r\in[\frac16,\frac32]$, $\iint|X|+\int|v|$ is bounded by an absolute constant. Since $\iint|v(x+y)|\le\int|v|$, also $\iint|u(x)+u(y)|$ is bounded, then $\int|u(x)+\int u|\,dx$, then $|2\int u|$ and finally $\int|u|$. Let $0<c_0\le1$ be an absolute constant with $\exp(-\int|u|-\int|v|)\ge c_0$.

\emph{The bound $M$ is not attained.} Put $h=e^v\le1$ and $q(x)=\int_0^1a(y)h(x+y)\,dy$. By Jensen's inequality $q\ge c_0$. The derivative of $J$ in $u$ in the direction $\chi$ is $2\int\chi(1-aq)$. Where $u>-M$ we may decrease $u$, so $aq\le1$ and $a\le1/c_0$ there; where $u=-M$ we have $a\le1$. So $a\le1/c_0$ almost everywhere, and for $M>\log(1/c_0)$ the set $\{u=M\}$ is null. Hence we may increase $u$ almost everywhere, so $aq\ge1$, and $q\le\int a\le1/c_0$ gives $a\ge c_0$. So $u>-M$ too, and $aq=1$ almost everywhere.

\emph{Conclusion.} Fix such an $M$ and define $f$ by the first formula in~\eqref{eq:form}. Then $\int f(x,y)\,dy=a(x)q(x)=1$ almost everywhere, $f$ is symmetric, and $\sigma_f=hc_a=1-h<1$ by~\eqref{eq:optimalv}. So $f$ is admissible, Lemma~\ref{lem:dual} holds with equality, and $\gamma=\Phi(f)=J(u,v)$. Both exponential integrals in $J$ equal $1$, which gives~\eqref{eq:gammavalue}. The admissible set and $F\mapsto\int D(\sigma_F)$ are convex and $r\log r$ is strictly convex, so the minimizer is unique up to null sets, and it has the second symmetry. The convolution $c_a$ is continuous. So $h$ and $q$ are continuous and positive, we may take $a=1/q$, and $\max t=1-\min h<1$.
\end{proof}

This proves Proposition~\ref{prop:minimizer}. From now on $a$, $h$, $f$ and $t$ are the continuous versions. So $f$ lies between two positive constants on $[0,1]^2$.

\begin{lemma}[Sum densities]\label{lem:sums}
For $d\ge3$ we have $0\le g_d\le\frac34$ and $\int D(g_d)\le\kappa$. Moreover $I\ge0$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:sums} and Proposition~\ref{prop:constants}]
The uniform density on the square is admissible with $\sigma=g_2$, where $g_2(s)=s$ on $[0,1]$ and $g_2(s)=g_2(2-s)$. Its value is $2\int_0^1D=\frac12$, so $\gamma\le\frac12$. In Lemma~\ref{lem:dual} take $u=\frac12\log3$ and $v=-\log(1+3g_2)$. The two exponential integrals add up to $\int_0^2e^v(1+3g_2)=2$, and
$J=1+\log3-2\int_0^1\log(1+3s)\,ds$. So
\[
\gamma\ge J=3+\log3-\tfrac83\log4>0.4018.
\]
The function $g_3$ equals $s^2/2$ on $[0,1]$ and $\frac34-(s-\frac32)^2$ on $[1,2]$ and is symmetric about $\frac32$. So $\max g_3=\frac34$ and $\int g_3^2=\frac{11}{20}$. For $d\ge3$, $g_{d+1}$ is an average of translates of $g_d$, so its maximum is no larger, and $\int D(g_{d+1})\le\int D(g_d)$ by Jensen's inequality. By~\eqref{eq:D}, $D(u)/u^2$ is increasing, so $\kappa\le\frac{11}{20}D(\frac34)/(\frac34)^2<0.395$. Finally $I\ge0$ by Jensen's inequality for $r\log r$, as $\int f=1$.
\end{proof}

\section{A random greedy matching}
\label{sec:greedy}

We use $n\log n-n\le\log n!\le n\log n-n+O(\log(n+1))$. A set of size $O(m)$ has $e^{o(m)}$ subsets with $o(m)$ elements. A martingale with $n$ increments bounded by $\delta$ deviates from its start by $x$ or more with probability at most $2\exp(-x^2/(2n\delta^2))$ (\emph{Azuma--Hoeffding}). The same bound holds for the deviation from the mean of a function of $n$ independent inputs that changes by at most $\delta$ if one input changes (\emph{McDiarmid}~\cite{McD}).

There are $R$ \emph{rows}, $c_1m\le R\le c_2m$ with constants $c_1,c_2>0$, and $O(m)$ \emph{resources}. Rows and resources are called \emph{elements} here. An \emph{option} $\omega$ consists of one row and a set of resources. It has $|\omega|$ elements, a bounded number, and a weight $b_\omega>0$. Different options may have the same elements. We assume that every element $v$ has \emph{degree} $\sum_{\omega\ni v}b_\omega=1+O(m^{-1/5})$, and that for any two elements $v\ne v'$
\begin{equation}\label{eq:H2}
\sum_{\omega\ni v,v'}b_\omega=O(1/m).
\end{equation}
The implied constants below depend only on those above, and $\Lambda$ denotes various constants times bounded powers of $\log m$.

\emph{The process.} At step $i=0,1,\dots$ put $p_i=1-i/R$. An option is \emph{live} if it is disjoint from all earlier choices. Choose a live option $\omega_i$ with probability $w_i(\omega)/W_i$, where $w_i(\omega)=b_\omega p_i^{1-|\omega|}$ and $W_i$ is the sum of $w_i$ over all live options. Let $L=R-\lceil R/\log^2m\rceil$. For $i\le L$ the powers $p_i^{-1}$ and $p_i^{-|\omega|}$ are at most $\Lambda$.

\begin{lemma}[Greedy matching]\label{lem:greedy}
Let $\Psi$ be a set of at most $m^{O(1)}$ real functions on the options, bounded by a common constant and fixed in advance.

\textup{(i)} With probability $1-o(1)$ the run is \emph{good}: the process makes $L$ steps, $\Delta=\max_{0\le i\le L}\Delta_i$ is at most $m^{-1/10}$, where $\Delta_i$ is defined in the proof, and, for all $i<L$, $j\le L$ and $\psi\in\Psi$,
\begin{gather}
W_i=(1+O(m^{-1/10}))Rp_i,\label{eq:weight}\\
\sum_{i<j}\psi(\omega_i)=\frac jR\sum_\omega b_\omega\psi(\omega)+O(m^{19/20}).\label{eq:tests}
\end{gather}
A run that ends before step $L$ is not good.

\textup{(ii)} The probability that the run is good and a given option $\omega$ is chosen at a step $i<R/2$ is at most $(1+o(1))b_\omega/2$. For two disjoint options $\omega,\omega'$ the probability that the run is good and both are chosen at such steps is at most $(1+o(1))b_\omega b_{\omega'}/4$. The $o(1)$ is uniform.
\end{lemma}
\begin{proof}
For a live element $v$ let $D_v(i)$ be the sum of $w_i(\omega)$ over the live options $\omega\ni v$. When $v$ is covered, freeze $D_v$. Let $\Delta_i=\max_v|D_v(i)-1|$ over all elements, with the frozen values for the covered ones, and stop at the first $i$ with $\Delta_i>m^{-1/10}$, or at $L$. What follows concerns steps before stopping. There are $Rp_i=R-i$ live rows and each option has one row, so $W_i=Rp_i(1+O(\Delta_i))>0$.

\emph{Hitting probabilities.} Let $S$ be a bounded set of $k$ live elements. By~\eqref{eq:H2} live options that contain two given elements have total weight at most $\Lambda/m$. Hence
\begin{equation}\label{eq:hit}
\Pro(\omega_i\cap S\ne\emptyset\mid\text{past})=\frac k{Rp_i}+O\Bigl(\frac{\Delta_i}{Rp_i}+\frac\Lambda{m^2}\Bigr),
\end{equation}
and the same holds for the event that $\omega_i$ meets $S$ but does not contain a further given element.

\emph{Drift.} Let $v$ be live. If $v\notin\omega_i$, an option $\omega\ni v$ survives if and only if $\omega_i$ misses $\omega\setminus\{v\}$, and then its weight is multiplied by $(p_{i+1}/p_i)^{1-|\omega|}=1+(|\omega|-1)/(Rp_i)+O(\Lambda/m^2)$. If $v\in\omega_i$, nothing changes. By~\eqref{eq:hit} with $k=|\omega|-1$ the terms of first order cancel, and the drift of $D_v$ is at most $C'\Delta_i/(Rp_i)+\Lambda/m^2$ in absolute value. Each change is at most $\Lambda/m$ by~\eqref{eq:H2}.

\emph{Concentration.} Subtract the drift and apply the Azuma--Hoeffding inequality with deviation $m^{-1/3}$. For each stopped martingale and each time the failure probability is at most $2\exp(-m^{1/3}/\Lambda)$. By the union bound over the $O(m)$ elements and $O(m)$ times, except with probability $o(1)$, $\Delta_j\le O(m^{-1/5})+\sum_{i<j}C'\Delta_i/(Rp_i)$ for all $j$ up to the stopping time. Since $\sum_{i<L}1/(Rp_i)=O(\log\log m)$, iteration gives $\Delta_j\le\Lambda m^{-1/5}<m^{-1/10}$ for large $m$. So the process does not stop before $L$, and~\eqref{eq:weight} holds.

\emph{Tests.} For $\psi\in\Psi$ let $Q_i=(Rp_i)^{-1}\sum w_i(\omega)\psi(\omega)$ over the live options. The factor $p_i^{-|\omega|}$ of $b_\omega\psi(\omega)/R$ has the relative change $|\omega|/(Rp_i)+O(\Lambda/m^2)$, which cancels against~\eqref{eq:hit} with $S=\omega$. So the drift of $Q$ is $O(\Delta_i/(Rp_i))+\Lambda/m^2$, and its steps are at most $\Lambda/m$. With the same failure probability for each of the $m^{O(1)}$ pairs $(\psi,i)$, the union bound gives $Q_i=Q_0+O(\Lambda m^{-1/10})$ for all $i\le L$ and $\psi\in\Psi$, except with probability $o(1)$. The conditional mean of $\psi(\omega_i)$ is $Q_iRp_i/W_i=Q_0+O(\Lambda m^{-1/10})$. The Azuma--Hoeffding inequality for the centered variables $\psi(\omega_i)$, with deviation $m^{2/3}$, and a union bound over $\psi$ and $j$ give~\eqref{eq:tests}.

\emph{Part \textup{(ii)}.} Discard a run at the first $i$ with $\Delta_i>m^{-1/10}$; good runs are never discarded. The probabilities below are joint with the event that the run is not yet discarded, and we do not renormalize or condition on later steps. By~\eqref{eq:hit}, a bounded set of $k$ elements that is live at step $i$ is still live at step $j\le\lceil R/2\rceil$ with probability at most $\prod_{i\le s<j}(1-k/(Rp_s)+O(m^{-11/10}))\le(1+o(1))(p_j/p_i)^k$. Given the past, a live option is chosen at step $i$ with probability at most $(1+o(1))b_\omega p_i^{-|\omega|}/R$. So $\omega$ is chosen at step $i$ with probability at most $(1+o(1))b_\omega/R$. For $\omega$ at step $i$ and $\omega'$ at step $j>i$ keep $\omega\cup\omega'$ live up to $i$ and $\omega'$ from $i+1$ to $j$; all powers of $p_i$ and $p_j$ cancel but for the factor $(p_i/p_{i+1})^{|\omega'|}=1+O(1/R)$, uniform for $i<R/2$, and the bound is $(1+o(1))b_\omega b_{\omega'}/R^2$. Sum over $i<R/2$, or over $i<j<R/2$ and both orders.
\end{proof}

\section{Pieces of a tree and options}
\label{sec:pieces}

\emph{Reduction.} If~\eqref{eq:A1} fails, there are $\eps>0$ and data as in Theorem~\ref{thm:lists}, for infinitely many $m$, with $\log(N/m!)<-mG(T)-\eps m$. So it suffices to find, in every sequence of data with $m\to\infty$, a subsequence along which $\log(N/m!)\ge-mG(T)-o(m)$. We pass to subsequences freely, first to one with $\lambda\to\lambda_*\in[0,1]$. Until the end of Section~\ref{sec:repair} let $\lambda_*<1$; Section~\ref{sec:star} treats $\lambda_*=1$.

The number $\nu$ of grid cells, the density $\xi$ of a reserve and the bound $K$ for the size of pieces are fixed as $m\to\infty$. Afterwards $K\to\infty$ with $\nu,\xi$ fixed, and finally $\xi\to0$ and $\nu\to\infty$. Constants and $o(\cdot)$ may depend on all three, but \emph{$K$-free} constants do not depend on $K$. By a diagonal argument we assume that $n_d/m$ and, for every $d$, the proportion of edges that join two nonleaves of degree at most $d$ converge. A \emph{nonleaf} is a vertex of degree at least two, and an edge at a leaf is \emph{pendant}.

\emph{Grid density.} Divide $[0,1]$ into $\nu$ equal cells, and let $\hat f$ be constant on each product of two cells, equal to the mean of $f$ there. Then $\hat f$ is symmetric with uniform marginals. Put $\hat t=\sigma_{\hat f}$ and $\hat I=\int\hat f\log\hat f$. As $f$ is continuous and positive, $\hat f\to f$ and $\hat t\to t$ uniformly and $\hat I\to I$ as $\nu\to\infty$. By Lemmas~\ref{lem:form} and~\ref{lem:sums} there are constants $L_1\ge1$ and $\rho<1$ such that for all large $\nu$ the density $\hat f$ is at most $L_1$ and bounded below by a positive constant, and $t$, $\hat t$ and all $g_d$, $d\ge3$, are at most $\rho$. Fix $\xi$ with $0<\xi<(1-\rho)/2$.

\emph{Pieces.} Let $K\ge4$ and root $T$ at a leaf. While some vertex of the current tree has at least $K$ edges below it, take a deepest such vertex $v$, \emph{omit} $v$, and detach the branches at its children, each together with the edge from $v$ to that child. Each detached branch is a \emph{piece} with at most $K$ edges. At the end the current tree has fewer than $K$ edges and, if it has any, is the last piece. Every step detaches at least $K$ edges, so at most $m/K$ vertices are omitted.

The pieces partition $E(T)$, and there are at least $m/K$ of them. A nonleaf that is not omitted is \emph{retained}. All its edges are in one piece, so its degree is at most $K$. Let $\bar n_d$ be the number of retained vertices of degree $d\ge2$, $\bar n=\sum_d\bar n_d$, and $\bar w=\frac1m(\bar n_2\hat t+\sum_{3\le d\le K}\bar n_dg_d)$. Then $\bar w$ vanishes outside $[0,K]$, $\int\bar w=\bar n/m$, and $\bar w\le\rho\bar n/m\le\rho(1-\lambda+\frac1m)$.

For a piece $P$ with $j$ edges let $f_P$ on $[0,1]^{E(P)}$ be the product of $\hat f(x_e,x_{e'})$ over the retained vertices of degree two in $P$, with edges $e,e'$. Linking $e$ to $e'$ at each such vertex joins the edges of $P$ into disjoint \emph{chains}. Integrate from the end of a chain and use that $\hat f$ has uniform marginals: $f_P$ is a probability density, each coordinate is uniform under it, different chains are independent, and two consecutive coordinates of a chain have the joint density $\hat f$. The edges at a retained vertex of degree $d\ge3$ lie in different chains, since $P$ has no cycle. So the sum at this vertex has the density $g_{(v)}=g_d$, and at a retained vertex $v$ of degree two it has the density $g_{(v)}=\hat t$. Any $r$ coordinates have a joint density of at most $L_1^r$, since iterated kernels of $\hat f$ are bounded by $L_1$.

\emph{Types and reserved sums.} If $\lambda_*>0$ (\emph{two types}), let $\cA$ be a uniformly random $\ell$-subset of $[m]$; the pendant edges will receive exactly the labels in $\cA$. Put $\pi_e=\lambda$ for pendant edges and $\pi_e=1-\lambda$ for the others. If $\lambda_*=0$ (\emph{one type}), let $\cA=\emptyset$ and $\pi_e=1$ for all edges. Put $c(s)=1-|\cA|/m$ for $0\le s\le1$ and $c(s)=1$ for $s>1$. For large $m$, $c\ge c_*$ with a $K$-free $c_*>0$.

Mark each integer in $[Km]$ independently with probability $\xi$. Let $\cH$ be the set of marked integers that are not in $\cA$, let $\cU=[Km]\setminus(\cA\cup\cH)$ and $u(s)=(1-\xi)c(s)$. For large $m$, $\bar w/u\le\rho_1$ with a $K$-free $\rho_1<1$, because $\rho<1-\xi$. An integer is \emph{safe} if it lies in $\cH$ or exceeds $Km$. Safe integers are kept for repairs.

\emph{Options.} The rows are the pieces. The resources are the labels in $[m]$ and the sums in $\cU$; a label $k$ and a sum $k$ are different resources. An option at $P$ assigns distinct labels $x_e$ to the edges of $P$, for two types labels in $\cA$ to the pendant edges and labels outside $\cA$ to the others, such that the sums $S_v$ at the retained vertices of $P$ are distinct and lie in $\cU$. Its resources are these labels and sums, and its weight is
\begin{equation}\label{eq:option}
b_\omega=m^{-j}f_P(x/m)\prod_{e\in E(P)}\pi_e^{-1}\prod_vu(S_v/m)^{-1}.
\end{equation}
As $j\le K$, $b_\omega$ is $m^{-j}$ up to bounded factors.

The labels $x_e$ and the sums $S_v$ are linear forms in the coordinates. A sum has at least two terms, and two vertices share at most one edge. So any two of these forms are linearly independent. Prescribing $k$ independent forms leaves at most $m^{j-k}$ tuples in $[m]^j$. A \emph{coincidence} is an equality between the values of two different forms. Coincidences occur for $O(m^{j-1})$ tuples and, among the tuples where one form has a given positive value, for $O(m^{j-2})$: the difference of two forms is either independent of the given form or a nonzero multiple of it. In the same way,~\eqref{eq:H2} holds: two resources prescribe two independent forms in one of $O(m)$ pieces or are incompatible, and a row and a resource prescribe one form in one piece.

\begin{lemma}[Degrees]\label{lem:degrees}
With probability $1-o(1)$ over $(\cA,\cH)$ the following hold with errors $O(m^{-1/5})$ in \textup{(i)}--\textup{(iii)}.

\textup{(i)} Every row and every label in $[m]$ has degree $1$.

\textup{(ii)} For $k\in\cU$ the total weight $d_k$ of the options with the sum $k$ is $\bar w(k/m)/u(k/m)$.

\textup{(iii)} For every piece $P$, the sum of $b_\omega\log f_P(x/m)$ over the options at $P$ is $\hat I$ times the number of retained vertices of degree two in $P$, and the sum of $b_\omega\sum_v\log u(S_v/m)$ is $\sum_v\int g_{(v)}\log u$.

\textup{(iv)} For $\chi=1$ and $\chi=(1-\bar w/u)\log(1-\bar w/u)$, $m^{-1}\sum_{k\in\cU}\chi(k/m)=\int_0^K\chi u\,ds+o(1)$.
\end{lemma}
\begin{proof}
For two types let $\cA$ first consist of independent choices with probability $\lambda$, with $c$, $u$, $\pi$ unchanged. This \emph{independent model}, for one type the actual law, has $O(Km)$ independent inputs, one for each integer. For two types it gives the actual law when conditioned on $|\cA|=\ell$, and $\Pro(|\cA|=\ell)\ge1/(m+1)$, since $\ell$ is a mode. So probabilities increase by a factor of at most $m+1$.

\emph{Means.} In a tuple without coincidences the events that $x_e$ has the right type and that $S_v\in\cU$ are independent with probabilities $\pi_e$ and $u(S_v/m)$, which cancel the factors in~\eqref{eq:option}. Tuples with coincidences contribute $O(1/m)$. So the mean degree of a row is $m^{-j}\sum_xf_P(x/m)+O(1/m)=1+O(1/m)$, because $f_P$ is constant on cells, and (iii) is similar. For a label $k$ condition on the input at $k$. There are $m\pi$ edges of its type, and each contributes $m^{-1}\pi^{-1}(1+O(1/m))$, since its coordinate is uniform. For $k\in\cU$ condition on the input at $k$. A retained vertex $v$ contributes the sum over the tuples with $S_v=k$. Solve for one coordinate at $v$. As a function of the others $f_P$ is constant on cells except across a bounded number of hyperplanes, which meet $O(m^{j-2})$ of the mesh cubes. So the contribution is $m^{-1}g_{(v)}(k/m)/u(k/m)+O(m^{-2})$, and summation gives (ii). In (iv), $\bar w$ is a polynomial with bounded coefficients on each of a bounded number of intervals and $1-\bar w/u$ is bounded below, so $\chi$ is Lipschitz there, and Riemann sums give the mean.

\emph{Concentration.} The input at one integer affects only options in which some form has this value. So it changes the degree of a row by $O(1/m)$. For the degree of a resource the input at its own integer is held fixed, and any other integer prescribes a second form, so the change is again $O(1/m)$. The means in (iv) change by $O(1/m)$. McDiarmid's inequality with deviation $m^{-1/5}$ gives failure probabilities $\exp(-\Omega(m^{3/5}))$, which beat the factor $m+1$ and the number $O(m)$ of statistics.
\end{proof}

\begin{lemma}[Candidates]\label{lem:candidates}
Either for some fixed $d$ a positive limiting proportion of all edges joins two nonleaves of degree at most $d$ \textup{(type I)}, or $\lambda_*>0$, only $o(m)$ nonleaves have no leaf as a neighbor, and for some fixed $d$ there are $\Omega(m)$ nonleaves of degree at most $d$ that have one \textup{(type II)}.
\end{lemma}
\begin{proof}
Suppose the first alternative fails. For given $d$ there are at most $2m/d$ vertices of degree above $d$, called high. A nonleaf of degree at most $d$ without a leaf neighbor either has a nonleaf neighbor of degree at most $d$, or at least two high neighbors. There are $o(m)$ of the first kind. The at least $2x$ edges from $x$ of the second kind to the at most $2m/d$ high vertices form a forest, so $x<2m/d$. So at most $4m/d+o(m)$ nonleaves have no leaf neighbor, for every $d$, that is, $o(m)$. Hence $(1-\lambda_*-o(1))m$ nonleaves have one, and for large $d$ at least $(1-\lambda_*)m/2$ of these have degree at most $d$. Then $\ell\ge(1-\lambda_*)m/2$, so $\lambda_*>0$.
\end{proof}

For type I all these edges are candidates. For type II take one pendant edge at each of these nonleaves of degree at most $d$. Discard candidates with an omitted end, at most $dm/K$. Two candidates \emph{interfere} if some edge meets an end of each. A candidate interferes with at most $2d(d+1)$ others. So for $K\ge K_0$ a greedy selection gives a family $\mathcal C$ of pairwise non-interfering candidates with $|\mathcal C|\ge\delta m$ and a $K$-free $\delta>0$. All edges that meet $g\in\mathcal C$ are in the piece of $g$, and every vertex is an end of at most one $g\in\mathcal C$. For $g\in\mathcal C$ let $x$ be its label and, for each nonleaf end $p$ of $g$, let $y_p$ be the sum of the labels at $p$ other than $x$. It has between $1$ and $d-1$ terms.

\emph{The test.} Let $z\in[m]$, and let $O$ be a set of at most $2B$ integers in $[0,(1+C)m^2]$. An option at the piece of $g$ \emph{passes} $(g,z,O)$ if all numbers $y_p+z$ ($p$ a nonleaf end of $g$) and $x+o$ ($o\in O$) are safe and different from each other, except that for type II the number $x+0$ need not be safe if $0\in O$.

\begin{lemma}[Tests]\label{lem:tests}
There is a $K$-free $\eta>0$ such that with probability $1-o(1)$ over $(\cA,\cH)$, for all $g\in\mathcal C$, $z$ and $O$, the options that pass $(g,z,O)$ have total weight at least $\eta$.
\end{lemma}
\begin{proof}
Work in the independent model. Consider tuples without coincidences in which the numbers $y_p+z$ and $x+o$, $o\ne0$, are different from each other and from all labels and sums of the tuple. Each excluded equality is a linear equation with a nonzero linear part or is impossible, as $z>0$ and $o\ne o'$. So $O(m^{j-1})$ tuples are excluded. For the others the inputs at the new integers are independent of the rest. A new integer in $[Km]$ is safe with probability at least $\xi c_*$, and larger ones are safe. For type I, $x\in\cH$ has conditional probability $\xi$. So the mean passing weight is at least $(\xi c_*)^{2B+2}-O(1/m)$. Put $\eta=\frac12(\xi c_*)^{2B+2}$. One input changes the passing weight by $O(1/m)$ and there are $m^{O(1)}$ tests. McDiarmid's inequality finishes the proof.
\end{proof}

\begin{lemma}[Equal partial sums]\label{lem:pairs}
There is a $K$-free $C_5$ such that for large $m$ the following holds. Let $g\ne g'$ be in $\mathcal C$, with nonleaf ends $p,p'$, and write $y=y_p$, $y'=y_{p'}$. If $g,g'$ are in the same piece, the options there with $y=y'$ have mean total weight at most $C_5/m$. If they are in different pieces, the mean of $\sum b_\omega b_{\omega'}$ over pairs of disjoint options at these pieces with $y=y'$ is at most $C_5/m$.
\end{lemma}
\begin{proof}
Let $j$ be the number of edges of the one or two pieces, and take their labels and sums together as forms. The supports of $y$ and $y'$ are disjoint. The labels in an option are distinct, and so are the sums. So a coincidence can only be of the form $x_e=S_v$. It is not forced by $y=y'$: if $S_v-x_e=\alpha(y-y')$ with $\alpha\ne0$, then $S_v$ equals $y$ or $y'$ as a form, say $y$. So the edges at $v$ are the at least two edges at $p$ other than $g$. Hence $v=p$, but $g$ is an edge at $p$. So $O(m^{j-2})$ tuples with $y=y'$ have a coincidence, and they contribute $O(m^{-2})$.

For the other tuples all labels and sums are different integers. In the independent model the probabilities cancel the factors of~\eqref{eq:option}. For one type this is the actual law. For two types $0<\lambda_*<1$, and conditioning on $|\cA|=\ell$ changes the probability of a given pattern at a bounded number of integers by a factor $1+O(1/m)$. So these tuples contribute at most $(1+o(1))m^{-j}\sum_{y=y'}\bar f(x/m)$, where $\bar f$ is $f_P$ or the product of the two densities. Let $r\le2(d-1)$ coordinates occur in $y$ and $y'$. For fixed values of these, the sum over the others is at most $2L_1^{2d}m^{j-r}$ for large $m$, by the bound for joint densities. At most $m^{r-1}$ values satisfy $y=y'$. So $C_5=3L_1^{2d}$ suffices.
\end{proof}

\section{Counting initial labelings}
\label{sec:initial}

Put
\begin{equation}\label{eq:LambdaK}
\Lambda_K=\frac{\bar n_2}m\hat I+\int_0^K\bigl[uD(\bar w/u)-\bar w\log u\bigr]ds.
\end{equation}

\begin{proposition}[Initial labelings]\label{prop:initial}
Let $K$ be large in terms of $\nu$, $\xi$ and the subsequence. There is a set $\mathcal L$ of labelings of $T$ with
\begin{equation}\label{eq:initial}
\log\frac{|\mathcal L|}{m!}\ge-m\Lambda_K-o(m),
\end{equation}
and for each $\varphi\in\mathcal L$ there are data $(\cA,\cH)$, a set of \emph{finished} pieces and a set $\mathcal C_\varphi\subseteq\mathcal C$ of candidates in finished pieces such that, with $K$-free constants $\delta,\eta,C_*$:
\begin{enumerate}
\item[\textup{(P1)}] all but $o(m)$ pieces are finished and, for two types, $\varphi$ maps the pendant edges onto $\cA$;
\item[\textup{(P2)}] the sums at the retained vertices of the finished pieces are distinct and lie in $\cU$;
\item[\textup{(P3)}] for all $z\in[m]$ and all $O$ as above, at least $\delta\eta m/3$ members $g$ of $\mathcal C_\varphi$ pass $(g,z,O)$ with the labels of $\varphi$;
\item[\textup{(P4)}] if $N_k$ is the number of pairs $(g,p)$, $g\in\mathcal C_\varphi$, $p$ a nonleaf end of $g$, with $y_p=k$, then $\sum_kN_k^2\le C_*m$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Auxiliary rows.} Call $(\cA,\cH)$ good if the conclusions of Lemmas~\ref{lem:degrees} and~\ref{lem:tests} hold, and fix a good pair. Let $M=|\cU|-\bar n$. By Lemma~\ref{lem:degrees}(iv), $|\cU|\ge(1-\xi)(K-1)m-o(m)$, so $M$ is of order $m$. Put $q_k=1-d_k$ for $k\in\cU$, which is bounded below as $\bar w/u\le\rho_1$, and $S=\sum_{k\in\cU}q_k$. Since $\sum_kd_k$ is the total weight of the options times their numbers of sums, it is $\bar n+O(m^{4/5})$, and $S=M+O(m^{4/5})$. Add $M$ auxiliary rows. Each has one option for every $k\in\cU$, the row with the sum $k$, of weight $q_k/S$. Now every sum $k$ has degree $d_k+Mq_k/S=1+O(m^{-1/5})$, every auxiliary row has degree $1$, and~\eqref{eq:H2} still holds. So Lemma~\ref{lem:greedy} applies, with a number $R$ of rows of order $m$. As tests $\psi$ use $|\omega|-1$; $\log f_P$ and $\sum_v\log u(S_v/m)$ on the options at pieces, extended by zero; the indicator of auxiliary options times $\log q_k$; and, for every $(z,O)$, the number of $g\in\mathcal C$ in the piece of $\omega$ for which $\omega$ passes $(g,z,O)$.

\emph{Early candidates.} Let $\mathcal C_\varphi$ consist of the members of $\mathcal C$ in pieces chosen at steps $i<\lfloor R/2\rfloor$. By~\eqref{eq:tests}, Lemma~\ref{lem:tests} and $|\mathcal C|\ge\delta m$, in a good run at least $\delta\eta m/2-o(m)$ of them pass $(g,z,O)$, for every $(z,O)$.

\emph{Second moment.} $\sum_kN_k^2$ counts the ordered pairs of (candidate, end) with equal $y$. Pairs with the same candidate number at most $4m$. For different candidates apply Lemma~\ref{lem:greedy}(ii) to one option or to two disjoint options, take the mean over $(\cA,\cH)$ and use Lemma~\ref{lem:pairs}. So the mean of $\sum_kN_k^2$, restricted to good $(\cA,\cH)$ and good runs, is at most $4m+(2m)^2(1+o(1))C_5/m$. By Markov's inequality there is a $K$-free $C_*$ such that for large $m$, with probability at least $\frac12$, $(\cA,\cH)$ is good, the run is good and $\sum_kN_k^2\le C_*m$. Hence for at least a quarter of all possible $\cA$ there is a good $\cH=\cH(\cA)$ for which, given $(\cA,\cH)$, the run is good with $\sum_kN_k^2\le C_*m$ with probability at least $\frac14$. Fix such an $\cH(\cA)$ for each such $\cA$.

\emph{Histories.} Fix one of these pairs. A \emph{history} is the sequence $(\omega_0,\dots,\omega_{L-1})$. If $p$ is its probability, $-\log p$ is the sum over $i<L$ of $\log W_i$, $(|\omega_i|-1)\log p_i$ and $-\log b_{\omega_i}$. For good runs we evaluate the three sums up to $o(m)$.

The first is $\log R!$ by~\eqref{eq:weight}, because $(R-L)\log R=o(m)$. For the second, $\sum_\omega b_\omega(|\omega|-1)$ is the sum of the degrees of all resources, $m+|\cU|+O(m^{4/5})$. By~\eqref{eq:tests} and partial summation the second sum is $(m+|\cU|)R^{-1}\sum_{i<L}\log p_i=-(m+|\cU|)$, as $\int_0^1\log p\,dp=-1$.

In the third sum consider first the options at pieces. At most $R-L$ pieces are not chosen, and they have $O(m/\log^2m)$ edges. So the factors $m^{-j}$ contribute $m\log m$, and the factors $\pi_e^{-1}$ contribute $\sum_e\log\pi_e$. By~\eqref{eq:tests} and Lemma~\ref{lem:degrees}(iii), the factors $f_P$ and $u^{-1}$ contribute $-\bar n_2\hat I$ and $m\int\bar w\log u$. The auxiliary options contribute $M\log M-\sum_{k\in\cU}q_k\log q_k$, and by Lemma~\ref{lem:degrees} the last sum is $m\int_0^Ku(1-\bar w/u)\log(1-\bar w/u)$. Let $Y$ be this integral, without the factor $m$. So every such history has probability at most $e^{-E+o(m)}$ with
\begin{align*}
E={}&\log R!-m-|\cU|+m\log m+\sum_e\log\pi_e\\
&-\bar n_2\hat I+m\int\bar w\log u+M\log M-mY,
\end{align*}
and since their total probability is at least $\frac14$, there are at least $e^{E-o(m)}$ of them.

\emph{From histories to labelings.} A set of $L$ options arises from at most $R!$ histories. Given its options at pieces, the auxiliary ones can be chosen in at most $M!\,e^{o(m)}$ ways, since at most $R-L$ auxiliary rows are unused and at most $M+K(R-L)$ sums are left, where $K(R-L)\log m=o(m)$. So there are at least $\exp(E-\log R!-\log M!-o(m))$ families of options at pieces. Fill the unchosen pieces, called unfinished, with the remaining labels in some way that respects the types. The labeling and the set of unfinished pieces, one of $e^{o(m)}$ sets, determine the family and, for two types, $\cA$, the set of labels of pendant edges. For two types there are at least $\frac14\binom m\ell$ choices of $\cA$, and $\log\binom m\ell=-\sum_e\log\pi_e+O(\log m)$. For one type there is one choice, $\cA=\emptyset$, and $\sum_e\log\pi_e=0$. With $\log M!=M\log M-M+o(m)$, $M-|\cU|=-\bar n=-m\int\bar w$ and $\log m!=m\log m-m+o(m)$ we get
\[
\log\frac{|\mathcal L|}{m!}\ge-m\int\bar w-\bar n_2\hat I+m\int\bar w\log u-mY-o(m),
\]
which is~\eqref{eq:initial} by the definition of $D$. For every $\varphi\in\mathcal L$ fix one history that leads to it.
\end{proof}

\section{Repair by exchanges of labels}
\label{sec:repair}

\begin{proposition}[Repair]\label{prop:repair}
For fixed $\nu,\xi$ there is a function $\theta(K)\to0$ as $K\to\infty$ such that for every large $K$, as $m\to\infty$ along the subsequence, $\log(N/m!)\ge-m\Lambda_K-\theta(K)m-o(m)$.
\end{proposition}
\begin{proof}
Let $\varphi\in\mathcal L$ with its data.

\emph{Marking.} Mark
(1)~all edges of unfinished pieces; (2)~one edge at each omitted nonleaf and one at each vertex $v$ with $F_v\ne\{0\}$; (3)~one edge at each retained vertex of a finished piece whose sum lies in $Z$; (4)~for one type, all pendant edges ($\ell=o(m)$ then); (5)~for type II, one edge at every nonleaf without a leaf neighbor ($o(m)$ of them).
At most $m/K+o(m)$ edges are marked. Next, for each marked edge that meets no other marked edge, mark one more edge that meets it. A vertex is \emph{touched} if it is an end of a marked edge. Finally, only for type II, (6)~for each untouched nonleaf $v$ whose sum is the label of an edge marked so far, mark one pendant edge at $v$. Such an edge exists by~(5). By~(1) and~(2) an untouched nonleaf is a retained vertex of a finished piece, so these sums are distinct and the number of marked edges at most doubles. Type II occurs only with two types. So the labels of the edges marked in~(6) are in $\cA$, whereas untouched nonleaves have sums in $\cU$. Hence, for type II, \emph{no untouched nonleaf has the label of a marked edge as its sum}.

Let $\mathcal M$ be the set of marked edges and $a=|\mathcal M|\le4m/K+o(m)$, and consider the components of the graph formed by $\mathcal M$. An edge marked in~(6) meets no other marked edge. So a component with a single edge arises only from~(6). Both ends of this edge have the list $\{0\}$, by~(2), and one of them is a leaf.

\emph{Untouched vertices} have the list $\{0\}$. The sums at untouched nonleaves are distinct and in $\cU\setminus Z$. If there is an untouched leaf, there are two types, and its label is in $\cA$. As $\cA\cap\cU=\emptyset$ and $Z\cap[m]=\emptyset$, all values at untouched vertices are distinct and avoid $Z$.

\emph{Donors.} A \emph{donor} is a candidate $g\in\mathcal C_\varphi$ with two untouched ends. At most $2a$ members of $\mathcal C_\varphi$ are not donors. As donors do not interfere, replacing the label of a donor changes neither $y_p$ for another donor nor the sum at a touched vertex.

\emph{Procedure.} Treat the components of $\mathcal M$ one after the other. In a component remove successively a leaf edge of the remaining tree, the first in a fixed order, and process the edges in this order. An edge that is not the last of its component has exactly one end without a later marked edge. This end is then \emph{completed}. The last edge completes both ends. The order depends only on $\mathcal M$.

When $e$ is processed it still has its label $z=\varphi(e)$. Choose an unused donor $g$, with label $x$, and exchange the two labels. Then the labels at a completed end $v$ of $e$ are final, and its values are $x+o_v+F_v$, where $o_v$ is the sum of the final labels of the other edges at $v$. Let $O$ be the union of the sets $o_v+F_v$ over the one or two completed ends. These are at most $2B$ integers in $[0,(1+C)m^2]$, known before $x$ is chosen. We require:
\begin{enumerate}
\item[\textup{(R1)}] If $e$ is the last but one edge of its component and $e^+$ is the last one, with ends $v\in e$ and $v'\notin e$, then the sets $o_v+F_v$ and $o_{v'}+F_{v'}$ for $e^+$ are disjoint. Here $o_v$ is $x$ plus a known number and $o_{v'}$ is known, so at most $B^2$ values of $x$ are excluded.
\item[\textup{(R2)}] The test $(g,z,O)$ is passed.
\item[\textup{(R3)}] None of the numbers $y_p+z$ ($p$ a nonleaf end of $g$) and $x+o$ ($o\in O$) is in $Z$, or is a value obtained before at a completed vertex or at a nonleaf end of a used donor, or is the label $\varphi(e')$ of an edge $e'\in\mathcal M$.
\end{enumerate}
At a last edge the sets for its two ends are disjoint, by (R1) if the component has at least two edges; for a single edge one end is a leaf with the set $\{0\}$, and the other has the list $\{0\}$ and $o_v>0$. So in every step the numbers in $O$ belong to different pairs $(v,\alpha)$, $\alpha\in F_v$.

\emph{The result is valid.} The values of the final labeling $\varphi'$ are of the following kinds: (a)~sums at untouched nonleaves that are not ends of used donors, which are distinct and in $\cU\setminus Z$; (b)~labels of untouched leaves that are not ends of used donors, in $\cA$; (c)~values $x+o$ at completed vertices; (d)~values $y_p+z$ at nonleaf ends of used donors; (e)~for type II, values $z=\varphi(e)$, $e\in\mathcal M$, at the leaf ends of used donors. They avoid $Z$. Values (c) and (d) are different from each other by (R2) and (R3). They are safe, hence not in $\cU\cup\cA$, with one exception: for type II the number $x+0$, a label in $\cA$ and the value at a leaf. It is not in $\cU$, and it differs from the values (b) and (e), which are labels of other edges. So (c), (d) differ from (a), (b). Values (e) differ from (a) by the statement in italics above, from (b) and each other as labels of different edges, and from (c), (d) by (R3). Finally $\cU\cap\cA=\emptyset$. So all values are distinct, and $\varphi'$ is counted by $N$.

\emph{Number of choices.} At any step at least $\delta\eta m/3$ members of $\mathcal C_\varphi$ satisfy (R2), by (P3); the labels at unused donors have not changed. We subtract at most $2a$ that are not donors, $a$ used ones and $B^2$ for (R1). The set $X$ of numbers forbidden in (R3) has $O_B(a)+o(m)$ elements. The conditions on $x+o$ exclude at most $2B|X|$ candidates. The conditions on $y_p+z$ exclude at most $\sum_{k\in X}N_{k-z}\le(|X|C_*m)^{1/2}$, by (P4) and the Cauchy--Schwarz inequality. Since $a\le4m/K+o(m)$ and $\delta,\eta,C_*,B$ are $K$-free, all these together are less than $\delta\eta m/6$ if $K$ is large and then $m$ is large. So each step has at least $c_0m$ choices, with $c_0=\delta\eta/6$.

\emph{Multiplicity.} Each $\varphi\in\mathcal L$ leads to at least $(c_0m)^a$ pairs of a labeling $\varphi'$ and a sequence of donors. Given $\varphi'$, $\mathcal M$ and the sequence of donors, reversing the exchanges recovers $\varphi$. So $\log|\mathcal L|-\log N$ is at most the maximum of $a\log(em/a)+a\log(1/c_0)$ over $a\le4m/K+o(m)$, plus $O(\log m)$. This is at most $\theta(K)m+o(m)$ with $\theta(K)=O((\log K+\log(1/c_0))/K)$. Combine this with~\eqref{eq:initial}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:A1} for $\lambda_*<1$]
For $0<c\le1$ and $0\le w<c$ put $\Gamma(c,w)=cD(w/c)-w\log c=w+(c-w)\log(c-w)-c\log c$. Then $\Gamma(1,w)=D(w)$, $\Gamma(1-\lambda,w)=D(\lambda+w)-D(\lambda)$, $\partial\Gamma/\partial w=-\log(c-w)$ and $\partial\Gamma/\partial c=\log(1-w/c)$. The integrand in~\eqref{eq:LambdaK} is $\Gamma(u,\bar w)$. For large $m$ we have $w\le\rho(1-\lambda+\frac1m)$ and $\lambda+w\le1$, so $G(T)=\frac{n_2}mI+\int_0^1\Gamma(1-\lambda,w)\,ds+\int_1^\infty\Gamma(1,w)\,ds$. Replacing $u=(1-\xi)c$ by $c$ changes the integral by $O(\xi)\int\bar w=O(\xi)$, since $\bar w/c'\le\rho_1$ for $(1-\xi)c\le c'\le c$. On $[0,1]$ we have $c=1-\lambda$ for two types, and for one type $c=1$ and $\lambda\to0$, which changes the integral by $o(1)$. Next, $\sum_{d\ge2}|n_d-\bar n_d|\le m/K$, where $\bar n_d=0$ for $d>K$. So $\int|w-\bar w|\le1/K+2\max|\hat t-t|$, and as $\log(c-w)$ is bounded on the range in question, replacing $\bar w$ by $w$ costs $O(1/K+\max|\hat t-t|)$. Finally $\bar n_2\hat I/m$ differs from $n_2I/m$ by at most $|\hat I|/K+|\hat I-I|$. By Proposition~\ref{prop:repair}, along the subsequence,
$\liminf(\frac1m\log\frac N{m!}+G(T))$ is at least
\[
-\theta(K)-O\bigl(\tfrac1K+\xi+\max|\hat t-t|+|\hat I-I|\bigr),
\]
where neither the left side nor the constant in $O$ depends on $K$, $\xi$, $\nu$. Let $K\to\infty$, then $\xi\to0$ and $\nu\to\infty$.
\end{proof}

\section{Trees with few vertices other than leaves}
\label{sec:star}

Now let $\lambda_*=1$. The number $q=m+1-\ell$ of nonleaves is $o(m)$. As $I\ge0$ and $D\ge0$ is increasing, $G(T)\ge0$, and it suffices to show $\log(N/m!)\ge-o(m)$. Call a leaf $v$ \emph{free} if $F_v=\{0\}$. Let $V_1$ be the set of nonleaves with at least four free leaf neighbors, and $r=|V_1|\le q$. Let $E_0$ consist of all edges between nonleaves, all edges at nonleaves outside $V_1$ and all edges at leaves that are not free. Then $|E_0|\le(q-1)+3q+o(m)=o(m)$. The other edges join $V_1$ to free leaves, so $r\ge1$ for large $m$. At each $v\in V_1$ choose two of these edges. Let $E_2$ be the set of the $2r$ chosen edges and $E_1$ the set of the others. So each $v\in V_1$ has $d_v\ge2$ edges in $E_1$, and $m_1=|E_1|=\sum d_v=m-o(m)$.

\emph{First phase.} Give the edges in $E_0\cup E_2$ labels above $m/2$. Every nonleaf then has two such labels, so its sum exceeds $m$. Hence the numbers $s(v)$ at leaves are distinct, avoid $Z$ and differ from all other values. It remains to make the \emph{large values} distinct and outside $Z$, namely $s(v)+\alpha$, $\alpha\in F_v$, at nonleaves and $s(v)+\alpha$, $0\ne\alpha\in F_v$, at the leaves that are not free. There are $o(m)$ of them.

Root $T$ at a vertex of $V_1$. Label $E_0$ in the order of decreasing depth of the lower end, and then $E_2$. When the edge from $v\notin V_1$ to its parent is labeled, the values at $v$ become final, and no other vertex outside $V_1$ becomes final then. Avoiding $Z$ and all earlier large values excludes $o(m)$ labels. So each step has at least $m/3$ choices for large $m$, and the first phase can be done in at least $(m/3)^{|E_0|+2r}$ ways such that the large values outside $V_1$ are distinct and avoid $Z$. Let $X$ be the union of $Z$ and these values, so $|X|=o(m)$.

\emph{Second phase.} Let $Y$ be the set of the $m_1$ remaining labels. We claim that at least $m_1!\,e^{-o(m)}$ bijections $E_1\to Y$ make the lists $s(v)+F_v$, $v\in V_1$, disjoint from each other and from $X$, uniformly over the outcomes of the first phase. This suffices, since then $N\ge(m/3)^{|E_0|+2r}m_1!\,e^{-o(m)}\ge m!\,e^{-o(m)}$.

If $r=1$, the only sum is at least $m_1^2/2$, whereas the elements of $X$ are $o(m^2)$. So all bijections are allowed. Let $r\ge2$, number $V_1$ as $v_1,\dots,v_r$ with $d_1\ge\dots\ge d_r\ge2$, and write $S_i=s(v_i)$, $F_i=F_{v_i}$. Let $s_0=|X|+Br+1=o(m)$ and $t_0=\lceil(ms_0)^{1/2}\rceil$, so $t_0=o(m)$ and $s_0=o(t_0)$. To \emph{treat} $v_i$ means to give labels to its edges in $E_1$ one at a time, where the last label must keep the list of $v_i$ away from $X$ and from the lists treated before. This excludes at most $Bs_0$ labels.

\emph{Case 1: $d_1\ge t_0$.} Treat $v_2,\dots,v_r$ and give the remaining labels to $v_1$. At the last label $y$ at $v_r$ we also require that the list of $v_1$ is good. Then $S_r=c+y$ and $S_1=c'-y$ with known $c,c'$, which excludes at most $Bs_0+B^2$ further values. At each of the $r-1$ restricted choices at least $t_0$ labels remain and $o(t_0)$ are excluded. So for large $m$ at least half of them are allowed, and there are at least $m_1!\,2^{-r}$ good bijections.

\emph{Case 2: $d_1<t_0$.} Let $p$ be minimal with $d_1+\dots+d_p\ge t_0$; this sum is less than $2t_0$. Treat $v_r,v_{r-1},\dots,v_{p+1}$ in this order, and then give the remaining labels to $v_1,\dots,v_p$ arbitrarily. Let every choice be uniform. As in Case~1, each outcome has probability at most $2^r/m_1!$. Let $V_2=\{v_r,\dots,v_{r'}\}$ be the longest initial segment of this order with $\sum d_i\le m_1/2$. For large $m$ it contains none of $v_1,\dots,v_p$, the set $E_3$ of the edges in $E_1$ at $V_2$ has at least $m_1/2-t_0\ge m/3$ elements, and at least $m/3$ labels are allowed at each choice while $V_2$ is treated.

Let $N_k$ be the number of pairs $(e,\alpha)$, $e\in E_3$ at $v_i$ and $\alpha\in F_i$, with $S_i-x_e+\alpha=k$, where $x_e$ is the label of $e$. Then $\sum_kN_k^2$ counts the coincidences $S_i-x_e+\alpha=S_{i'}-x_{e'}+\alpha'$. For $i=i'$ there are at most $B^2m$. For $i\ne i'$ let $v_{i'}$ be treated later. As $d_{i'}\ge2$, it has an edge in $E_1$ other than $e'$. Condition on all labels before that of the last such edge $e''$. As $x_{e'}$ cancels in $S_{i'}-x_{e'}$, the coincidence prescribes the label of $e''$. So its probability is at most $3/m$, the mean of $\sum_kN_k^2$ is at most $4B^2m$, and with probability at least $\frac12$ it is at most $8B^2m$. So this holds for at least $m_1!\,2^{-r-1}$ outcomes, the \emph{inputs}.

For $i=1,\dots,p$ in turn let $e_i$ be a fixed edge in $E_1$ at $v_i$, with label $z$. Choose an edge $e\in E_3$, with label $y$, at a vertex $v_j\in V_2$ not used before for this purpose, and exchange the two labels. Then $S_i$ becomes $S_i+y-z$, $S_j$ becomes $S_j-y+z$, and no large value outside the lists of $v_i$ and $v_j$ changes. Let $X'$ be the union of $X$ and the current lists of all members of $V_1$ except $v_i,\dots,v_p$, so $|X'|<s_0$. We require that the new lists of $v_i$ and $v_j$ avoid $X'$ and each other. This excludes at most $B|X'|$ edges $e$ for the list of $v_i$, at most $\sum_{k\in X'}N_{k-z}\le(8B^2m|X'|)^{1/2}$ for the list of $v_j$, which has not changed since the input, at most $B^2r$ for the two lists, as $S_i+y-z+\alpha=S_j-y+z+\alpha'$ determines $y$ for given $j,\alpha,\alpha'$, and the edges at the fewer than $p$ vertices used before, at most $p\,d_p\le d_1+\dots+d_p<2t_0$. All this is $o(m)$, so at least $m/4$ choices remain at each step. After $p$ steps all lists of $V_1$ are disjoint from each other and from $X$. The final bijection and the chosen edges determine the input. So the number of good bijections is at least $m_1!\,2^{-r-1}(m/4)^pm^{-p}=m_1!\,e^{-o(m)}$. This proves the claim and, with Section~\ref{sec:repair},~\eqref{eq:A1}.\qed

\section{The linear lower bound}
\label{sec:linear}

\begin{proof}[Proof of~\eqref{eq:A2}]
We show that, uniformly over all trees,
\begin{equation}\label{eq:linear}
G(T)\le\gamma-(\gamma-\kappa)\frac bm-\frac\ell{20m}+o(1).
\end{equation}
Let $c=1-\lambda$, $\alpha=n_2/m$ and $\beta=b/m$. Then $\alpha+\beta=c+\frac1m>0$. Let $q=\alpha/(\alpha+\beta)$ and $p=w/(\alpha+\beta)=qt+(1-q)\bar g$, where $\bar g$ is a weighted mean of the $g_d$, $d\ge3$. This is a probability density with $p\le\rho<1$. Replace $w$ by $cp$ and $n_2/m$ by $cq$ in~\eqref{eq:G}. As $w-cp=p/m$, this changes $G$ by a uniform $o(1)$. For $0<c\le1$ we have $D(\lambda+cp)-D(\lambda)=cD(p)-cp\log c$, and $D(cp)\le c^2D(p)=cD(p)-c\lambda D(p)$ by~\eqref{eq:D}. For $c=0$ the tree is a star, all explicit terms on the right-hand side of the next display are $0$, and $G\le o(1)$ by the replacement above. With $P_1=\int_0^1p$,
\[
G\le c\Bigl[qI+\int_0^\infty D(p)\Bigr]-(c\log c)P_1-c\lambda\int_1^\infty D(p)+o(1).
\]
By convexity and Lemma~\ref{lem:sums}, $\int D(p)\le q\int D(t)+(1-q)\kappa$. So the first term is at most $c[q\gamma+(1-q)\kappa]=\gamma-\gamma\lambda-(\gamma-\kappa)c(1-q)$, and $|c(1-q)-\beta|\le\frac1m$. As $t$ is symmetric about $1$ and $\int_0^1g_d=1/d!$, $P_1\le\frac q2+\frac{1-q}6=\frac16+\frac q3$. By~\eqref{eq:D}, $-c\log c=\lambda-D(\lambda)\le\lambda(1-\frac\lambda2)$. By Jensen's inequality and $\int_1^2t=\frac12$, $\int_1^\infty D(p)\ge\int_1^2D(qt)\ge D(\frac q2)$. So $G\le\gamma-(\gamma-\kappa)\beta-\lambda E(\lambda,q)+o(1)$ with
\[
E(\lambda,q)=\gamma-\Bigl(1-\frac\lambda2\Bigr)\Bigl(\frac16+\frac q3\Bigr)+(1-\lambda)D\Bigl(\frac q2\Bigr).
\]
This is affine in $\lambda$. First, $E(1,q)\ge\gamma-\frac14>0.15$. Second, $E(0,q)=\gamma-[\frac16+\frac q3-D(\frac q2)]$. The bracket is concave in $q$ with derivative $\frac13+\frac12\log(1-\frac q2)$, so its maximum is at $1-\frac q2=e^{-2/3}$ and equals $e^{-2/3}-\frac16<0.3468$. Hence $E(0,q)>0.4018-0.3468=0.055$, and $E\ge\frac1{20}$ throughout. This proves~\eqref{eq:linear}, and~\eqref{eq:A2} follows from~\eqref{eq:A1}.
\end{proof}

\section{The upper bound and the equality case}
\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{thm:trees}]
The lower bound is~\eqref{eq:A2} with $F_v=\{0\}$ and $Z=\emptyset$.

\emph{Chains and records.} Link the two edges at each vertex of degree two. This joins the $m$ edges into $h_0=m-n_2$ chains. From $\sum_v(\deg v-2)=-2$ we get $b\le\ell-2$, and as $n_2=m+1-\ell-b$, $1\le h_0=\ell+b-1\le2\ell$. Fix an order and orientations of the chains. For an antimagic labeling record the labels of the first edges of the chains, as an ordered tuple, and the set $\mathcal T_1$ of the labels of last edges. Let $\mathcal T_0$ be the set of labels of first edges. There are at most $m^{h_0}\binom m{h_0}$ records. Each label $i\notin\mathcal T_1$ has a successor $j$, the label of the next edge of its chain. This gives a bijection $[m]\setminus\mathcal T_1\to[m]\setminus\mathcal T_0$, which together with the record determines the labeling. The $m-h_0$ numbers $i+j$ are the sums at the vertices of degree two. So they are distinct elements of $[2m]$.

\emph{Arrays.} Fix a record with $n_*>0$ labelings. A \emph{real row} for each $i\in[m]\setminus\mathcal T_1$ chooses its successor $j$, a \emph{column}, and thereby occupies the sum $i+j$. Then $m+h_0$ \emph{auxiliary rows} choose the other $m+h_0$ sums in $[2m]$ bijectively. An \emph{array} consists of all choices, so there are $n_*(m+h_0)!$ arrays. With $a,h,f$ from Lemma~\ref{lem:form} give the choice $j$ of row $i$ the weight $f(\frac im,\frac jm)$, and the choice $s$ of an auxiliary row the weight $h(\frac sm)$. Every sum in $[2m]$ occurs exactly once. So the product $W$ of all weights in an array has the logarithm $2\sum_{i\le m}\log a(\frac im)+\sum_{s\le2m}\log h(\frac sm)+O(h_0)$, and by~\eqref{eq:gammavalue} and the continuity of $\log a$ and $\log h$
\begin{equation}\label{eq:arrayweight}
\log W=m(\gamma-1)+O(h_0)+o(m).
\end{equation}

\emph{Entropy.} Take a uniformly random array and, independently, uniform times in $[0,1]$ for the rows, and reveal the rows in this order. The logarithm of the number of arrays is the sum of the mean conditional entropies of the choices. If a row makes the choice $z$, of weight $w_z>0$, with conditional probability $p_z$, and $Z_0$ is the sum of $w_z$ over a set containing all possible choices, then $\sum p_z\log(w_z/p_z)\le\log Z_0$ by Jensen's inequality. Hence
\begin{equation}\label{eq:entropy}
\log\bigl(n_*(m+h_0)!\bigr)+\E\log W\le\sum_{\text{rows}}\E\log Z_{\text{row}},
\end{equation}
where $Z_{\text{row}}$ is the sum over all choices whose column and sum (for an auxiliary row, whose sum) are still unused.

Condition on the array and on the time $1-p$ of the real row $i$, whose choice is $j_0$. Let $j\ne j_0$ be another column in $[m]\setminus\mathcal T_0$. It is used by a real row $i'\ne i$. The sum $i+j$ is used by a row other than $i$, which uses $i+j_0$, and other than $i'$, which uses $i'+j$. So $j$ is available if and only if two different rows are later than $i$, which has probability $p^2$. Therefore the conditional mean of $Z_i$ is at most $\max f+p^2\sum_{j=1}^mf(\frac im,\frac jm)=O(1)+(1+o(1))mp^2$, uniformly in $i$. For an auxiliary row every sum other than its choice is used by one other row, and the bound is $O(1)+(1+o(1))mp$, as $\int h=1$. By Jensen's inequality $\E\log Z_{\text{row}}$ is at most the integral of the logarithm of these bounds over $p\in[0,1]$, which is $\log m-2+o(1)$ for real rows and $\log m-1+o(1)$ for auxiliary ones. By~\eqref{eq:arrayweight} and~\eqref{eq:entropy},
$\log n_*$ is at most $(m-h_0)(\log m-2)+(m+h_0)(\log m-1)-m(\gamma-1)-\log((m+h_0)!)+O(h_0)+o(m)$. Insert $\log((m+h_0)!)\ge(m+h_0)(\log m-1)$, add the logarithm of the number of records and subtract $\log m!\ge m\log m-m$. The terms with $\log m$ cancel, and
\[
\log\frac{A(T)}{m!}\le-\gamma m+\log\binom m{h_0}+O(h_0)+o(m).
\]
The last three terms are $O(h_0\log(em/h_0))+o(m)$. The function $x\log(em/x)$ is increasing on $(0,m]$. If $2\ell\le m$, then $h_0\log(em/h_0)\le2\ell\log(em/\ell)$. If $2\ell>m$, then it is at most $m<2\ell\log(em/\ell)$. All implied constants are absolute.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:path} and~\ref{cor:minimal}]
As $\gamma>\kappa$, every tree has the lower bound $-\gamma m-o(m)$, and the path, where $\ell=2$, has the upper bound $-\gamma m+o(m)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equality}]
Put $X_i=\log(A(T_i)/m_i!)+\gamma m_i$. By Theorem~\ref{thm:trees} there are an absolute $M_0$ and a function $\omega(m)\to0$, both independent of the sequence, with
\begin{equation}\label{eq:both}
\frac{\ell_i}{20}-\omega(m_i)m_i\le X_i\le C_0\ell_i\log\frac{em_i}{\ell_i}+\omega(m_i)m_i
\end{equation}
whenever $m_i\ge M_0$. Let $\eps>0$. If $\ell_i=o(m_i)$, then $|X_i|\le\eps m_i$ for all members with $m_i$ large, because $x\log(e/x)$ is increasing on $(0,1]$ and tends to $0$ as $x\to0$. Conversely, if $|X_i|\le\eps m_i/40$ and $\omega(m_i)\le\eps/40$, the left inequality gives $\ell_i\le20(X_i+\omega(m_i)m_i)\le\eps m_i$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
Suppose a labeling is counted by $N$. As $1\le s(v)\le2m-1$ and $s(v)\ne m+1$, no $s(v)$ is divisible by $m+1$. For $v\ne v'$ the number $s(v)-s(v')$ is not $0$ or $\pm(m+1)$, and it is less than $2(m+1)$ in absolute value. So the $m+1$ sums lie in different residue classes modulo $m+1$, none of them the class of $0$, which is impossible.
\end{proof}

\section{Numerical illustration}
\label{sec:numerics}

No theorem depends on this section. The program \texttt{compute.py} solves $aq=1$ and $h=1/(1+c_a)$ (Section~\ref{sec:variational}) on a grid in floating point. It finds $\gamma\approx\val{gamma}$, $e^{-\gamma}\approx\val{base}$, $\max t\approx\val{tmax}$ and $I\approx\val{ent}$.

A complete search over the $\val{treenum}$ trees with $2$ to $\val{treem}$ edges confirms that for each number of edges only the path has the smallest count~\cite{Hughes}. For $m=3,\dots,\val{pathm}$ the path with $m$ edges has $\val{path3}$, $\val{path4}$, $\val{path5}$, $\val{path6}$, $\val{path7}$, $\val{path8}$, $\val{path9}$ and $\val{path10}$ antimagic labelings. Rounded, $-\frac1m\log(A/m!)$ runs from $\val{rate6}$ to $\val{rate5}$, below $\gamma$.

Without its error term~\eqref{eq:A2} is false for the path with $m=5$ edges, where $\log(\val{path5}/5!)<\val{lognum}<\val{linnum}<-5\gamma+\frac1{10}$.

\section{Formal verification}
\label{sec:lean}

The numbered statements of Section~\ref{sec:intro} and the summary below, a consequence, are proved in Lean~4 with Mathlib, without \texttt{sorry}, \texttt{native\_\allowbreak{}decide} or an outside result as a hypothesis.

\begin{corollary}[Summary]\label{cor:summary}
Proposition~\ref{prop:constants}, Theorems~\ref{thm:lists}, \ref{thm:trees} and~\ref{thm:equality}, Corollary~\ref{cor:path} and the first bound of Corollary~\ref{cor:minimal} hold, and $\gamma$ is attained by an $f$ with the symmetries in Proposition~\ref{prop:minimizer}. For some $m_0$ and $C_1$, $|\log(A(B_{m,k})/m!)+k\log2|\le C_1k^2/m$ if $m\ge m_0$ and $1\le k\le m/10$. Moreover $\gamma\le\frac12<\log2$, and $\log(A(T)/m!)\ge-\gamma n_2-\kappa b-o(m)$ does not hold uniformly over all trees.
\end{corollary}

These are the 13 theorems of \texttt{Challenge.lean}. Section~\ref{sec:trust-boundary} names the declarations and axioms and counts 10 as main results, all but Lemmas~\ref{lem:uniform} and~\ref{lem:spider} and Proposition~\ref{prop:sparse}. The Lean audit record \texttt{fidelity.json} marks 13 entries as main. They are the same 10 results, with two entries each for \texttt{uniform\_\allowbreak{}lower\_\allowbreak{}bound} (Theorem~\ref{thm:lists}), \texttt{path\_rate} (Corollary~\ref{cor:path}) and \texttt{paths\_\allowbreak{}minimize} (Corollary~\ref{cor:minimal}). \texttt{Verify.lean} asks for the axioms of the 903 theorems of the library. The axiom coverage below adds 19 definitions \texttt{\_\allowbreak{}flat\_\allowbreak{}ctor} made by the compiler.

In Lean $\log0=0$, so each lower bound there also states $N>0$ or $A(T)>0$. Admissible densities must have an integrable $f\log f$, which changes neither $\gamma$ nor $f$. The Lean proof (\texttt{sources/\allowbreak{}lean-\allowbreak{}proof.md}) often takes another route.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Paths\penalty1000{}Asymptotically\penalty1000{}Minimize\penalty1000{}Number\penalty1000{}Antimagic\penalty1000{}Labelings} ($922$ declarations axiom-checked in the sealed snapshot, plus $61$ generated lemmas; $903$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $13$ of $23$ ($57\%$) proved in pure-kernel Lean~4; $10$ written, left out of the Lean counts (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 13/13 exact (automated check only). Witnesses (PathsAsymptoticallyMinimizeNumberAntimagicLabelings/axioms.out): 8 of 8 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($20$ definitions, $13$ theorem signatures), $8$ of $8$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/exponential-rate-antimagic-labelings-trees}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:uniform}: Uniform sums & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}uniform\penalty5000{}Sum\_\allowbreak{}law} \\
Proposition~\ref{prop:constants}: Constants & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}constants\_\allowbreak{}bounds} \\
Proposition~\ref{prop:minimizer}: Minimizer & Lean Kernel & \texttt{Antimagic\penalty1000{}Trees.\allowbreak{}minimizer\_\allowbreak{}exists\_\allowbreak{}unique} \\
Theorem~\ref{thm:lists}: Lower bound with lists & Lean Kernel & \texttt{Antimagic\penalty1000{}Trees.\allowbreak{}uniform\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:trees}: All trees & Lean Kernel & \texttt{Antimagic\penalty1000{}Trees.\allowbreak{}tree\_\allowbreak{}count\_\allowbreak{}bounds} \\
Corollary~\ref{cor:path}: Paths & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}path\_\allowbreak{}rate} \\
Corollary~\ref{cor:minimal}: Paths are asymptotically minimal & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}paths\_\allowbreak{}minimize} \\
Theorem~\ref{thm:equality}: Equality case & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}rate\_\allowbreak{}iff\_\allowbreak{}leaves} \\
Lemma~\ref{lem:spider}: The tree $B_{m,k}$ & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}spider\_\allowbreak{}spec} \\
Theorem~\ref{thm:spider}: Legs of length two & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}spider\_\allowbreak{}count} \\
Corollary~\ref{cor:degree}: No bound with only the costs $\gamma$ and $\kappa$ & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}no\_\allowbreak{}degree\_\allowbreak{}bound} \\
Proposition~\ref{prop:sparse}: Dense lists & Lean Kernel & \texttt{Antimagic\penalty5000{}Trees.\allowbreak{}sparsity\_\allowbreak{}needed} \\
Lemma~\ref{lem:dual}: Weak duality & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:form}: Form of the minimizer & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:sums}: Sum densities & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:greedy}: Greedy matching & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:degrees}: Degrees & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:candidates}: Candidates & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:tests}: Tests & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:pairs}: Equal partial sums & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:initial}: Initial labelings & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:repair}: Repair & Written & No Lean theorem compared; see the text \\*
Corollary~\ref{cor:summary}: Summary & Lean Kernel & \texttt{Antimagic\penalty1000{}Trees.\allowbreak{}antimagic\_\allowbreak{}tree\_\allowbreak{}rate} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Data availability and use of AI}

This paper's public repository holds the Lean package, with its sources and check receipts, and in \texttt{paper/} the program \texttt{compute.py} behind Section~\ref{sec:numerics}. The theorems, their written proof, the Lean proof and this text were produced by AI systems. An AI system of another model family checked the written proof. The Lean package records in \texttt{fidelity.json} a comparison of its statements with a list of the claims. It was made by a fresh session of the model family that wrote these statements, not by another family. The Lean proofs were checked by the Lean kernel. No human mathematician has yet refereed the proof.

\end{document}